\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}
\usepackage[sc]{mathpazo}
\usepackage[expansion=true,protrusion=true]{microtype}
\usepackage[a4paper,textwidth=154mm,textheight=237mm,centering,headheight=14pt,headsep=7mm,footskip=10mm]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{gray}{0}
\usepackage[colorlinks=true,allcolors=linkblue,pdfencoding=auto,psdextra]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newcommand{\papertitle}{Sharp generator thresholds for finite group characters}
\newcommand{\paperby}{Kevin Cui}
\hypersetup{pdftitle={\papertitle},pdfauthor={\paperby},
 pdfsubject={Ordinary and projective characters of finite groups},
 pdfkeywords={finite groups, virtual characters, restriction, minimal generators}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\reg}{Reg}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Inf}{Inf}
\newcommand{\gen}{\mathrm d}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title[Generator thresholds for characters]{\papertitle}
\author{\paperby}
\date{}

\begin{document}
\begin{abstract}
Let $f$ be a complex class function of degree $d$ on a finite group. Suppose
its restriction to every subgroup generated by at most $k$ elements is a
character. We prove that $f$ is a character if $d<2^k-1$, or if $f$ is an
integral virtual character and $d<2^{k+1}-2$. Both bounds are sharp. For
$k\ge 2$ we classify the minimal failures at equality. The proof passes to a
projective representation on a multiplicity space and uses the structure of
finite groups requiring more generators than any proper quotient. We also
obtain sharp refinements under restrictions on prime divisors or elementary
abelian sections.
\end{abstract}
\maketitle

\section{The test size}\label{sec:result}

Can the trace of a representation be recognized by looking at a few group
elements at a time? Here the data on a tuple consist of the values of a
single function on the \emph{whole subgroup} generated by the tuple.
Different tuples may use different representations, with no chosen
identifications on overlaps.

All groups are finite. A character is the trace of a finite-dimensional
complex representation, including the zero representation. Write $R_{\Z}(G)$
for the integer span of $\Irr(G)$, $\gen(G)$ for the least number of
generators, $\Phi(G)$ for the Frattini subgroup, and $\reg_G$ for the regular
character. The degree of a function is its value at the identity.

\begin{theorem}\label{thm:main}
Let $k\ge 1$. Suppose a class function $f$ on $G$ restricts to a character
on every subgroup generated by at most $k$ elements. Let $d=f(1)$.
Then $f$ is a character if either
\[
 \text{\rm (i)}\quad d<2^k-1
 \qquad\text{or}\qquad
 \text{\rm (ii)}\quad f\in R_{\Z}(G)\ \text{ and }\ d<2^{k+1}-2.
\]
Both strict bounds are best possible.
\end{theorem}

For $k\ge2$ conjugacy invariance follows already by testing each element
with a conjugator. To see sharpness, put $E=C_2^{k+1}$ and consider
\begin{equation}\label{eq:endpoints}
 f_1=\tfrac12\reg_E-\one_E,\qquad f_2=\reg_E-2\cdot\one_E .
\end{equation}
The index of any proper subgroup $H$ is even and
$\reg_E|_H=[E:H]\reg_H$. Thus both restrictions are characters, whereas
the trivial coefficients on $E$ are $-1/2$ and $-1$, respectively.
Adding any number of copies of a fixed nontrivial linear character preserves
the obstruction. Hence for each $d\in\Z_{\ge0}$ the least positive $k$ valid
uniformly over finite groups is
\[
 1+\lfloor\log_2(d+1)\rfloor\quad\text{for class functions},\qquad
 \lfloor\log_2(d+2)\rfloor\quad\text{for virtual characters}.
\]
For example, two generators suffice through degree five in the second case.
Already on $C_2^3$, degree six can conceal a negative multiplicity.

\begin{theorem}\label{thm:equal}
Let $k\ge2$. At equality in either degree bound, retain the other hypotheses
of Theorem~\ref{thm:main} and suppose the conclusion fails. Choose any
inclusion-minimal $B\le G$ with $f|_B$ not a character. Then $B$ is a
$2$-group, $B/\Phi(B)\cong E$, and $f|_B$ is a linear twist of the inflation
of the corresponding $f_i$ in \eqref{eq:endpoints}. Conversely every such
twist on $B$ fails on $B$ and succeeds on every proper subgroup.
\end{theorem}

\step{Relation to other criteria}
Brauer's criterion tests virtual integrality on elementary subgroups
\cite[Chs.~10--11]{Serre}. Taylor's characteristic-zero pseudocharacter
theorem \cite[Thm.~1]{Taylor} gives a different sufficient test for
$d\ge1$. Its trace identity involves $d+1$ elements, so genuine restrictions
on all $(d+1)$-generated subgroups imply the identity on every tuple.
Our logarithmic bound counts generators per subgroup. The number of
subgroups and function evaluations can still be large.

For virtual characters the $k=1$ hypothesis is precisely Wong's weak
arithmetic Heilbronn condition. Take $n(H,\varphi)=
\langle f|_H,\varphi\rangle_H$ for $H$ cyclic or $H=G$ and use reciprocity
\cite[Def.~2.1 and Thm.~2.3]{Wong}. In particular, the $k=1$ case of
Theorem~\ref{thm:main}(ii) is the Stark lemma \cite[Cor.~2.6]{Wong}.
Our minimality condition concerns only proper restrictions. We impose no
additional positivity conditions on monomial pairings or proper quotients.

\step{Reduction}
Replace $G$ by an inclusion-minimal failure $B$ and continue to write $f$
for the restriction. Then $r=\gen(B)\ge k+1$ and all proper restrictions
are characters. It suffices to prove
\begin{equation}\label{eq:main}
 d\ge 2^{r-1}-1,\qquad d\ge 2^r-2\quad\text{if } f\in R_{\Z}(B).
\end{equation}
Indeed an endpoint failure in Theorem~\ref{thm:equal} forces $r=k+1$.
For $r=2$, degree zero forces $f=0$ by cyclic restriction. In degree one,
$|f|=1$ everywhere, so if $f$ is virtual it is a single irreducible with
positive sign by orthogonality. Henceforth $r\ge3$.

\section{Integrality and a line count}\label{sec:lines}

We record a calculation also used for integral failures. Suppose $B$ has
an elementary abelian quotient $C_p^m$, and identify its dual $V$ with
a subgroup of the linear characters of $B$. Write $V$ additively.
Partition the linear characters into cosets $\lambda V$, with
$c_v=\langle f,\lambda v\rangle_B$ in a coset. These numbers are real
since $f(x^{-1})=\overline{f(x)}$ by cyclic restriction.
For $0\ne w\in V$, summing over the affine line of direction $w$ gives
\begin{equation}\label{eq:line}
 \sum_{i=0}^{p-1} c_{v+iw}
 =\langle f|_{\ker w},(\lambda v)|_{\ker w}\rangle_{\ker w}
 \in\Z_{\ge0}.
\end{equation}
Indeed $\sum_i w^i$ is $p$ times the indicator of $\ker w$. Each coset
total is nonnegative by partition into parallel lines. Put
$L_q(j)=1+q+\cdots+q^{j-1}$, with $L_q(0)=0$.

Suppose first that $f\notin R_{\Z}(B)$. By Brauer's criterion $B=P\times C$
for a $p$-group $P$ and a cyclic $p'$-group $C$, since every proper
restriction is genuine. Elementary groups are monomial. Each nonlinear
irreducible comes from a linear character of a proper subgroup, so its
coefficient is a nonnegative integer by Frobenius reciprocity.
The quotient $P/\Phi(P)$ has rank $r$ by the Burnside basis theorem and
coprimality. Use \eqref{eq:line} with this quotient and put $L=L_p(r)$.

If all entries are nonnegative, take a smallest nonintegral entry $c$.
Each of the $L$ lines through it has sum at least one and contains another
nonintegral entry. Removing the centre leaves at least
$\max(c,1-c)\ge1/2$ on each line. Hence $d\ge c+L/2>2^{r-1}-1$.

Otherwise take a negative entry $-a$. In a plane through it, sum the
$p+1$ lines through the centre and subtract the plane sum. Both quantities
are integers by \eqref{eq:line}, and the difference is $-pa$. Counting the
other points of the coset once each gives
\[
 d\ge (L-1)a\ge 1+p+\cdots+p^{r-2}\ge 2^{r-1}-1.
\]
Equality forces $p=2$, $a=1/2$, and zero sum on every line through the
centre. Every other point of this coset then has coefficient $1/2$.
All nonlinear coefficients vanish. Each other coset has total zero,
so every line in it has sum zero. Every pair is a line, forcing all its
entries to vanish. We obtain a linear twist of $\reg_{P/\Phi(P)}/2-\one$
inflated to $B$. If $C\ne1$, restriction to $P$ still fails, contrary to
minimality. This resolves the nonintegral case.

\section{Keeping the negative coefficient}\label{sec:block}

Now suppose $f\in R_{\Z}(B)$. Choose a quotient $Q=B/N$ of least order
with $\gen(Q)=r$. Every proper quotient of $Q$ needs at most $r-1$
generators. Fix an irreducible $\chi$ with negative coefficient in $f$.
It is primitive by reciprocity. In particular its restriction to every
normal subgroup is homogeneous. Otherwise $B$ transitively permutes
several isotypic summands and induction from the proper stabilizer of
one summand recovers $\chi$.

Write $\chi|_N=e\lambda$ for an invariant irreducible $N$-type $\lambda$
on $U$. We use the multiplicity-space version of Clifford theory
\cite[Chs.~6, 11]{Isaacs}. We give the construction since the common
multiplier and compatibility with proper restrictions are essential.

\begin{lemma}\label{lem:block}
There is a normalized unitary multiplier $\alpha$ on $Q$ and a virtual
$\alpha$-character $X=\sum_i m_i\tr P_i$ of $Q$ with a negative
coefficient, genuine for the restricted multiplier on every proper
subgroup. Here $m_i\in\Z$ and the $P_i$ are pairwise inequivalent
irreducible $\alpha$-representations. Its degree $D$ satisfies
\begin{equation}\label{eq:cost}
 0<D=X(1)=\langle f|_N,\lambda\rangle_N,\qquad d\ge\lambda(1)D.
\end{equation}
Every negatively occurring $P_i$ restricts homogeneously to every normal
subgroup of $Q$.
\end{lemma}

\begin{proof}
Also write $\lambda$ for the representation. For coset representatives
choose unitary $S_b$ implementing conjugation on $U$, with $S_1=I$.
Extend by $S_{nb}=\lambda(n)S_b$. Since $S_b\lambda(n)S_b^{-1}
=\lambda(bnb^{-1})$, the scalar $S_bS_cS_{bc}^{-1}$ given by Schur's
lemma depends only on the cosets of $b,c$. Its inverse defines $\alpha$.

For $N\le J\le B$ and any $J$-module $Y$, define on $\Hom_N(U,Y)$
\[
 P(\bar b)T=Y(b)T S_b^{-1}\qquad(b\in J).
\]
The conjugation relation preserves equivariance, and $N$ acts trivially,
so the formula is independent of the lift. It satisfies
$P(x)P(y)=\alpha(x,y)P(xy)$. Evaluation identifies $U\otimes\Hom_N(U,Y)$
with the $\lambda$-isotypic part of $Y$, with $b$ acting by
$S_b\otimes P(\bar b)$. The scalar factors cancel. These constructions
are inverse on modules of this type and commute with restriction to
intermediate subgroups. They therefore preserve irreducibility and
distinguish all irreducibles above $\lambda$.

Apply the construction additively to $f$. The constituent $P_-$ corresponding
to $\chi$ keeps its negative coefficient. On a proper subgroup of $Q$ the
construction uses a genuine representation of its proper inverse image.
Homogeneity for every negative constituent follows by applying the same
construction on the inverse image of a normal subgroup.

Finally $f|_N$ is genuine, giving the degree comparison. If $D=0$, cyclic
restriction forces $X$ to vanish identically. This contradicts independence
of the irreducible $\alpha$-characters. Indeed one may make the matrices
unitary by averaging an inner product. The usual Schur orthogonality proof
applies to matrix coefficients because the factors cancel in the action
$T\mapsto P_i(x)T P_j(x)^{-1}$.
\end{proof}

\begin{lemma}\label{lem:scalar}
Suppose $T\lhd Q$ and $Q/T$ is noncyclic. If $u\in T$ acts by $zI$ in a
representation affording $X|_T$, then $P_i(u)=zI$ for every $m_i\ne0$.
\end{lemma}
\begin{proof}
For each $x\in Q$, the subgroup $\langle T,x\rangle$ is proper. A genuine
realization there restricts to the given one up to equivalence, so
$\alpha(u,x)X(ux)=zX(x)$. Expanding gives
\[
 \sum_i m_i\tr\bigl((P_i(u)-zI)P_i(x)\bigr)=0
 \qquad(x\in Q).
\]
Orthogonality of matrix coefficients gives the assertion.
\end{proof}

This is a scalar form of the kernel argument in \cite[pp.~470--471]{Gin}.
If $Q=TJ$ and $T$ acts by common scalars, then $P_i(tj)$ is a common
scalar times $P_i(j)$. Restriction to $J$ thus preserves invariant subspaces
and intertwiners, hence irreducibility and inequivalence.

\section{The group-generation input}\label{sec:crown}

Put $s=r-1\ge2$. If $Q$ is abelian, it has an elementary abelian quotient
of rank $r$, so $Q=C_p^r$ by minimality. Otherwise the theorem of Dalla
Volta and Lucchini \cite[Thm.~1.4]{DL}, as restated in \cite[Thm.~2.1]{Tr},
identifies $Q$ with a crown-based power
\[
 L_n=\{(x_1,\ldots,x_n)\in L^n:x_1M=\cdots=x_nM\},\qquad n\ge2.
\]
Here $M$ is the unique minimal normal subgroup of $L$, complemented
if abelian. In particular $\gen(L)\le s$ since $L$ is a proper quotient.
This structural input and the generator lifting estimate below use results
depending on the classification of finite simple groups.

If $M$ is abelian then $\gen(L_n)\le\max\{\gen(L),n+1\}$ by
\cite[Thm.~2.2(i)]{Tr}, whence $n\ge s$. In this case
$Q=V^n\rtimes H$, with $V=M$ a nontrivial faithful simple
$\F_p H$-module and $H=L/M\ne1$. Indeed the centralizer of $M$ in a
complement is normal in $L$ and intersects $M$ trivially.

If $M$ is nonabelian then
\begin{equation}\label{eq:large}
 n>|M|^{s-8/5}>2^s.
\end{equation}
Indeed $L$ is monolithic primitive. Its nilpotent Frattini subgroup
cannot contain $M$, so a maximal subgroup not containing $M$ has trivial core.
The coordinate copy $M_1$ is minimal normal in $Q$ by surjectivity onto
$L$. Lift $s$ generators of $Q/M_1$, padding by identities as needed.
If the first inequality failed, the parameter
$\lceil8/5+\log_{|M|}n\rceil$ in \cite[Prop.~6]{LT} would be at most $s$.
One could adjust the lifts by elements of $M_1$ to generate $Q$, a
contradiction. The last inequality uses $|M|\ge60$ and $s\ge2$.

\subsection*{Nonabelian minimal normal subgroup}
Write $M_i$ for the coordinate copies and set $T=M_1\cdots M_{n-1}$.
Then $Q/T\cong L$ is noncyclic. In the genuine realization of $X|_T$ no
$M_i$ with $i<n$ can act entirely by scalars. Otherwise
Lemma~\ref{lem:scalar} gives common scalars on $M_i$ for all constituents.
The subgroup $J=\{x\in Q:x_i=x_n\}$ is proper and $Q=M_iJ$. By the
observation after that lemma, the negative coefficient survives on $J$.

Each $M_i$ is perfect. Matrices from distinct factors commute exactly,
since their scalar commutator is multiplicative in each variable.
Consequently each irreducible summand on $T$ is a tensor product of
projective irreducibles of the factors, up to a common cochain. Indeed,
take one factor at a time. Its isotypic spaces are stable under all other
factors, which then act on the multiplicity space. The scalar needed to
multiply the coordinate matrices in a fixed order depends only on
$\alpha$. A factor with only one-dimensional actions would act by common
scalars, since the ratio of two such actions is a linear character of a
perfect group. Thus every factor contributes local dimension at least
two in some summand. A summand accounting for $j$ factors costs at least
$2^j\ge 2j$ dimensions. Summing gives
\begin{equation}\label{eq:nonab}
 D\ge 2(n-1)>2^{s+1}-2 .
\end{equation}

\section{The abelian case with nontrivial action}\label{sec:abelian}

Let $Q=A\rtimes H$ with $A=V^n$, $H\ne1$ and $n\ge s$. On $A$ the
scalar commutators $\alpha(x,y)/\alpha(y,x)$ define an $H$-invariant
alternating form $\beta$ with values in the $p$th roots of unity, identified
with the additive group of $\F_p$. Since $A$ is a direct sum of simple
modules we may write, with an $H$-stable complement $W$,
\[
 R=\rad\beta\simeq V^a,\qquad A=R\oplus W,\qquad W\simeq V^b,\qquad a+b=n.
\]
Every irreducible on $A$ with this multiplier has degree
$\delta=|V|^{b/2}$. Indeed the matrices on $R$ are scalar, and off $R$
conjugation multiplies the trace by a scalar other than one. The squared
character norm is therefore $|R|\delta^2/|A|=1$.

Since $P_-|_A$ is homogeneous, $R$ acts by scalars on $P_-$. Multiply
all matrices at each group element by a common unit scalar, chosen to make
$P_-(u)=I$ for $u\in R$. This replaces $\alpha$ by a cohomologous
multiplier, still denoted by $\alpha$. The new actions on $R$ are ordinary
representations and
$P_i(x)P_i(u)P_i(x)^{-1}=P_i(xux^{-1})$ for $u\in R$. Indeed all scalar
errors are common to all constituents and are one on $P_-$.

\begin{lemma}\label{lem:count}
Let $D_0$ be the signed degree of the constituents trivial on $R$,
$q=|\End_H V|$ and $h=1+\dim_{\F_p} V$. Then
\begin{equation}\label{eq:count}
 D\ge D_0+h\delta L_q(a),\qquad D_0\ge0,\qquad
 D_0\ge\delta\ \text{ if } b>0 .
\end{equation}
One may replace $h$ by any lower bound for the lengths of the nonzero
$H$-orbits in the dual of $R$.
\end{lemma}
\begin{proof}
Taking $R$-invariants in the genuine restriction to $R$ gives $D_0\ge0$.
The invariant space of each irreducible is either zero or the whole
space, by exact conjugation. If $b>0$, the quotient $Q/R$ is noncyclic
because $H$ acts nontrivially on $W$. If $D_0=0$, each genuine realization
on $\langle R,x\rangle$ has zero $R$-fixed space. Its trace on that space,
\[
 |R|^{-1}\sum_{u\in R}\alpha(u,x)X(ux),
\]
is also the value at $x$ of the signed $R$-trivial part. This would
vanish for every $x$, contrary to the occurrence of $P_-$. Hence $D_0$
is a positive multiple of $\delta$.

Every constituent nontrivial on $R$ has nonnegative coefficient. In fact
its $R$-weights form a nonzero $H$-orbit, while negative constituents
are homogeneous on $R$ and there is no nonzero fixed weight. Project
the orbit onto a coordinate of $(V^*)^a$ on which it is nonzero.
The images span $V^*$ and their sum, with repetitions, is fixed and
therefore zero. This is a nontrivial linear relation even in characteristic
$p$, proving the orbit bound $h$. Each weight space is $A$-stable and
has dimension at least $\delta$.

For every maximal $H$-submodule $U<R$, put $J_U=(U\oplus W)\rtimes H$.
Since $RJ_U=Q$, the $R$-trivial irreducibles stay irreducible and
distinct on $J_U$. To cancel the negative coefficient at $P_-|_{J_U}$,
some positive constituent nontrivial on $R$ must contain this restriction.
It has a $U$-fixed vector and therefore is trivial on $U$, by normality
and exact conjugation. It cannot serve two distinct $U$, whose sum would
be $R$. Finally $R\cong V^a$ has $q^a-1$ nonzero $H$-maps to $V$.
Their kernels are exactly the maximal submodules and each kernel occurs
$q-1$ times. This gives \eqref{eq:count}.
\end{proof}

\step{A small symplectic exception}
Any totally isotropic $H$-submodule acts by scalars on $P_-$ since the
matrices commute and the restriction is homogeneous. Hence it lies in
$R$. Each simple summand of $W$ therefore has nonzero, and thus
nondegenerate, restricted form. If $b>0$ the dimension of $V$ over
$\F_p$ is even. If $|V|=4$ we must have $b\le1$. Otherwise take a simple
summand in $W$ and an isomorphic simple summand in its orthogonal
complement in $W$. A binary plane has a unique nonzero alternating form,
so the graph of an $H$-isomorphism between the two summands is a
nonzero totally isotropic submodule of $W$, a contradiction.

\step{Strict inequality}
If $b=0$, \eqref{eq:count} gives $D>2(2^n-1)$, since either $h\ge3$,
or $h=2$ and $q=|V|\ge3$ by nontriviality of the action. If $b>0$ then
$h\ge3$ and $\delta\ge2^b$. For $a>0$,
\[
 D\ge (1+3(2^a-1))2^b\ge 2^{n+1}.
\]
For $a=0$ we have $b=n\ge2$, so the preceding paragraph excludes
$|V|=4$. Consequently $D\ge|V|^{n/2}\ge 2^{n+1}$.
In all cases $D>2^{s+1}-2$.

\section{The remaining quotient and equality}\label{sec:equality}

It remains to treat $Q=C_\ell^r$ for a prime $\ell$. Every cyclic
subgroup is normal. Its projective image is generated by one matrix
and scalars, so homogeneity forces it to act by scalars on $P_-$.
Consequently $P_-$ has dimension one. Dividing each constituent by this
same projective character removes the multiplier. The result $Y$ is an
ordinary virtual character of degree $D$, genuine on all proper subgroups,
with trivial coefficient $-m$ for some integer $m\ge1$.

Apply \eqref{eq:line} on the dual of $Q$, centring the lines at the
trivial character. Each line must supply at least $m$ away from the centre.
Thus
\begin{equation}\label{eq:elem}
 d\ge\lambda(1)D\ge \lambda(1)m(\ell+\ell^2+\cdots+\ell^{r-1})
   \ge 2^r-2.
\end{equation}
Together with the two strict cases this proves Theorem~\ref{thm:main}.

Equality in \eqref{eq:elem} requires $\ell=2$, $m=\lambda(1)=1$, and
coefficient one at every other point. Thus $Y=\reg_Q-2\cdot\one_Q$
and $\chi$ has degree $\lambda(1)\dim P_-=1$. Equality in
\eqref{eq:cost} gives $f|_N=d\lambda$. Each $\langle N,g\rangle$ is
proper because $Q$ is noncyclic. Its genuine representation acts on
$N$ by $\lambda$ scalars. Hence $f(ng)=\lambda(n)f(g)$, so $f/\chi$
factors through $Q$. All constituents of $f$ therefore lie over $\lambda$,
and $f=\chi\cdot\Inf_Q^B Y$.

No proper subgroup of $B$ surjects onto $Q$, since inflation along a
surjection preserves the obstruction. Hence $N\le\Phi(B)$, and
$\Phi(B)$ maps into $\Phi(Q)=1$, giving $N=\Phi(B)$. A Sylow
$2$-subgroup maps onto $Q$ and must equal $B$. Conversely every proper
subgroup of a finite $2$-group has proper image in the Frattini quotient.
Together with Section~\ref{sec:lines} this proves Theorem~\ref{thm:equal}.

\section{Two refinements for integral virtual characters}\label{sec:extra}

Throughout this section $f\in R_{\Z}(G)$ satisfies the local hypothesis of
Theorem~\ref{thm:main}. A section of a group is a quotient of a subgroup.

\begin{theorem}\label{thm:refine}
Each of the following conditions suffices for $f$ to be a character, and
both degree bounds are sharp within the indicated classes.
\begin{enumerate}
\item For a prime $p$, no prime smaller than $p$ divides $|G|$, and
$d<p+p^2+\cdots+p^k$.
\item $k\ge2$, $G$ has no section isomorphic to $C_2^{k+1}$, and $d<3^k-1$.
\end{enumerate}
At equality in (2), the example below gives all minimal failures up
to inflation from the Frattini quotient and linear twist.
\end{theorem}

\begin{proof}[Proof of part \textup{(1)}]
The case $p=2$ is Theorem~\ref{thm:main}. Otherwise $G$ is solvable by
the odd order theorem \cite{FT}. For a minimal failure $B$ with
$r\ge3$ we have $s=r-1\ge k$ and nonabelian $M$ cannot arise.
For an elementary abelian quotient use \eqref{eq:elem} with $\ell\ge p$.
In the case of Section~\ref{sec:abelian}, $q\ge p$, and each nonzero
orbit length is a nontrivial divisor of $|H|$, hence at least $p$.
If $b=0$, \eqref{eq:count} gives $D\ge pL_p(n)\ge pL_p(s)$.
For $b>0$ it gives
\[
 D\ge |V|^{b/2}(1+pL_p(a))\ge |V|^{b/2}p^a .
\]
Here $|V|^{1/2}/p>p/(p-1)$. This follows from $\sqrt p>p/(p-1)$
if $|V|\ge p^3$. Otherwise $|V|=\ell^2$ for a prime $\ell\ge p$.
If $\ell=p$, then $|H|$ divides $p(p-1)^2(p+1)$, so $H$ is a $p$-group.
In characteristic $p$ this contradicts faithful nontrivial irreducible
action, by counting orbits on $V$. Thus $\ell\ge p+2$, proving the claim.
It follows that $D>p^n p/(p-1)>pL_p(s)$.

For completeness, suppose there is a counterexample for $k=1$ with $d<p$,
and choose one of least group order, denoted by $B$. Each proper restriction
is genuine, and all its irreducible constituents are linear since their
degrees divide the subgroup order. If $B$ is abelian, it has a quotient
$C_\ell^2$ with $\ell\ge p$. Applying \eqref{eq:line} to a negative entry
and using the nonnegative totals of the other cosets gives $d\ge\ell$.

Assume $B$ nonabelian. Choose $J\lhd B$ with quotient cyclic of prime order.
Each constituent of $f|_J$ is $B$-invariant, since its orbit has size
at most $d<p$. Thus $f$ is constant with value $d$ on $[J,B]=B'$,
the equality following from cyclicity of $B/J$. If $1\ne K\lhd B$,
$K\le B'$ and $B/K$ is noncyclic, each $\langle K,x\rangle$ is proper
and its genuine representation kills $K$. Hence $f$ descends to $B/K$.
The descended function is integral by inflation and orthogonality, and
its cyclic restrictions are genuine by lifting a generator. This contradicts
minimality. Consequently $B/B'$ is cyclic and $B'$ is minimal normal,
hence elementary abelian. Also $[B',B]=B'$, since otherwise $B'$ would
be central and $B$ abelian. Each negative constituent restricts
homogeneously to $B'$ with an invariant linear type, necessarily trivial.
Since $f|_{B'}=d\one_{B'}$, no positive constituent can be nontrivial
on $B'$ either. Thus $f$ comes from the cyclic quotient and is genuine.

For sharpness, on the dual of $C_p^{k+1}$ give the origin coefficient
$-1$, one other point of each line through it coefficient $1$, and all
remaining points coefficient zero. This has degree $pL_p(k)$.
Restriction to a proper subgroup sums over positive-dimensional affine
spaces, each giving a nonnegative total.
\end{proof}

\begin{proof}[Proof of part \textup{(2)}]
We show that $d\ge3^s-1$ for a minimal failure $B$ with $r=s+1\ge3$
and no quotient $C_2^r$. This suffices since $s\ge k$ and such a quotient
would give a forbidden section of $G$. In \eqref{eq:elem} the bound follows from
$\ell\ge3$. In \eqref{eq:nonab} use $n>60^{s-8/5}$, whose right side
exceeds $5$ at $s=2$ and grows by a factor of $60$ at each step.

In Section~\ref{sec:abelian}, suppose first that $q\ge3$. For $b=0$
use $D\ge2L_3(n)=3^n-1$. For $b>0$ and $|V|\ge9$, we have
$D\ge3^b(1+3L_3(a))\ge3^n$. The remaining case has $|V|=q=4$ and
$b=1$, giving $D\ge 2+6L_4(n-1)=2\cdot4^{n-1}\ge3^n-1$.

For $q=2$ (needed only for the stronger local bound) put
$t=\dim_{\F_2}V\ge2$. The power $L_n$ is the first
one requiring more than $s$ generators, since dropping a coordinate
gives a proper quotient. The formula after \cite[Thm.~2.7]{DL} and
\cite[Thm.~A]{AG} give
\[
 n=1+t(s-1)-\dim_{\F_2}H^1(H,V)\ \ge\ t(s-2)+2 .
\]
The cohomology estimate applies since $H$ acts faithfully and irreducibly.
If $t\ge3$ and $s\ge3$ then $D\ge2^n\ge2^{3s-4}>3^s-1$.
If $t\ge3$ and $s=2$, then $b=0$ gives $D\ge4(2^n-1)$.
For $b>0$, $t$ is even and at least four, so
$D\ge4^b(1+4(2^a-1))\ge2^{a+2b}\ge8$.
If $t=2$, the irreducible subgroup $H\le\GL_2(2)$ contains a normal
subgroup of order three. By averaging, a cocycle can be adjusted by a
coboundary to vanish there. Its remaining values are then fixed by that
subgroup, hence zero. Thus $n=2s-1$, and $b\le1$ gives
$D\ge3(2^n-2)>3^s-1$.

For sharpness take $G=A\rtimes C_2$ with $A=C_3^k$ and inversion action.
Its Sylow $2$-subgroup has order two. For the affine permutation character
$\pi$ on $A$ and the quotient sign $\varepsilon$, the function
$f=\pi+\varepsilon-2\cdot\one$ has degree $3^k-1$, trivial coefficient
$-1$ and restriction $\reg_A-\one_A$ to $A$. Each proper subgroup mapping
onto $C_2$ has at least two orbits on $A$ by divisibility of orders,
so its restriction is genuine. We need $k+1$ generators since one
reflection converts the others into translations, which must span $A$.
For $k=1$ this gives a minimal failure of degree two on $S_3$, explaining
the restriction $k\ge2$ in Theorem~\ref{thm:equal}.

\step{Equality under the section hypothesis}
Now $s=k$. Both \eqref{eq:elem} and \eqref{eq:nonab} are strict relative
to $3^s-1$. In Section~\ref{sec:abelian}, $V$ has odd characteristic,
since otherwise $\dim_{\F_2}V\ge2$ and $V^n$ contains a forbidden section.
Hence $b>0$ would give $|V|\ge9$ and strict inequality. Equality in
$D\ge h L_q(n)\ge 2 L_3(s)$ forces $n=s$, $h=2$, $q=3$ and $D_0=0$.
Thus $Q=C_3^k\rtimes C_2$ as above and $d=D$, $\lambda(1)=1$.

Here $R=A$ acts trivially on $P_-$ after normalization. The quotient is
cyclic, so $P_-$ is linear. Divide by it as in Section~\ref{sec:equality}.
In the resulting $Y$ the trivial and sign coefficients are $-m,m$ with
$m\ge1$, since $D_0=0$. Inducing one weight from each nontrivial
inverse pair on $A$ gives all remaining irreducibles, one per hyperplane
$U$ (the kernel), by reciprocity and the sum of degree squares.
Only the one indexed by $U$ contributes to the $U\rtimes C_2$-fixed
space among these inductions, with multiplicity one since $C_2$ swaps
its weight lines. Each coefficient is therefore at least $m$.
Now $D=2L_3(k)$ forces $m$ and all these coefficients to equal one.
Decomposing the action on $Q/C_2$ gives $Y=\pi+\varepsilon-2\cdot\one$.
As in Section~\ref{sec:equality}, $f|_B=\chi\cdot\Inf_Q^B Y$ and
$N\le\Phi(B)$. The maximal subgroups $A$ and all $U\rtimes C_2$
intersect trivially, so $\Phi(Q)=1$ and $N=\Phi(B)$. Conversely, the
Frattini property ensures that every proper subgroup has proper image.
\end{proof}

\clearpage
\section{A nonlinear obstruction}\label{sec:example}

The following example illustrates why one must handle negative constituents
that are not induced from linear characters. It has a $C_2^3$ section,
so is outside the class in Theorem~\ref{thm:refine}(2).

Let $B=(Q_8\times R)\rtimes C_3$, $R=C_2^2$. A generator cycles
$i,j,k$ and the three nonzero elements of $R$. Let $W$ be the natural
two-dimensional character of $Q_8\rtimes C_3\subset\mathrm{SU}(2)$ inflated
to $B$. In unit quaternions the element $-(1+i+j+k)/2$ realizes the
generator. Let $\omega$ be a nontrivial character of $C_3$ and $T$ the
permutation character on $R$ under affine transformations minus $\one$.
Then
\[
 f=W(T+\omega+\bar\omega-\one)
\]
has degree eight and coefficient $-1$ at $W$. Indeed $W|_{Q_8}$ is
irreducible, $T|_R$ has no invariants, and the three twists of $W$ have
different values on the chosen generator. The abelianization is $C_3$,
so there is no subgroup of index two from which to induce $W$.

Here $Z=Z(Q_8)$ lies in $\Phi(B)$ since it is central of order two and
contained in the derived group. Modulo $Z$ we obtain
$\F_4^2\rtimes C_3$ with scalar action. After choosing a generator of
the quotient $C_3$ among the images of a generating tuple, the remaining
elements can be made translations. Two independent translations are
required and suffice, so $\gen(B)=3$.

On $Q_8\times R$ we have $f=W(T+\one)$. Every other maximal subgroup
$J$ meets the translation group modulo $Z$ in an $\F_4$-line, by
maximality and invariance under the scalar action. If $R\le J$, then
$J/R$ is cyclic of order six and $W|_J=\lambda(\omega+\bar\omega)|_J$
for the linear character $\lambda$ of $J/R$ of order two. This follows
by restricting the determinant-one representation to its central
involution and an element of order three. Hence $f|_J=(WT)|_J+2\lambda$.
Otherwise $J$ complements $R$. On $J$ we have
$WT=W(\one+\omega+\bar\omega)$, since both sides vanish outside the
inverse image of the translations, and inside that subgroup $W$ vanishes
off $Z$ while $T|_Z=3\one_Z$. Thus $f|_J=2W(\omega+\bar\omega)|_J$.
This proves that all proper restrictions are genuine.

\section*{Computation and provenance}
The proofs above do not require computation. The ancillary Python script
checks finite examples, including the maximal subgroups in
Section~\ref{sec:example}. The Lean files verify selected lemmas on
multiplicity spaces, matrix coefficients, dimension bounds and equality
under explicit hypotheses. The full theorems are proved in writing.
OpenAI Codex was used extensively in developing the arguments, searching
the literature, drafting and revising the text, and preparing the formal
and computational checks.


\begin{thebibliography}{W}
\bibitem[AG]{AG}
M. Aschbacher and R. Guralnick,
\href{https://doi.org/10.1016/0021-8693(84)90183-2}{Some applications of the first cohomology group},
J. Algebra \textbf{90} (1984), 446--460.
\bibitem[DL]{DL}
F. Dalla Volta and A. Lucchini,
\href{https://doi.org/10.1017/S1446788700001312}{Finite groups that need more generators than any proper quotient},
J. Austral. Math. Soc. Ser. A \textbf{64} (1998), 82--91.
\bibitem[FT]{FT}
W. Feit and J. G. Thompson,
\href{https://msp.org/pjm/1963/13-3/pjm-v13-n3-p01-s.pdf}{Solvability of groups of odd order},
Pacific J. Math. \textbf{13} (1963), 775--1029.
\bibitem[G]{Gin}
H. Ginsberg,
\href{https://doi.org/10.1016/j.jalgebra.2010.09.043}{Unfaithful minimal Heilbronn characters of finite groups},
J. Algebra \textbf{331} (2011), 466--481.
\bibitem[I]{Isaacs}
I. M. Isaacs, \emph{Character Theory of Finite Groups}, Academic Press,
New York, 1976.
\bibitem[LT]{LT}
A. Lucchini and D. Thakkar,
\href{https://doi.org/10.1016/j.jalgebra.2023.11.012}{The minimum generating set problem},
J. Algebra \textbf{640} (2024), 117--128.
\bibitem[S]{Serre}
J.-P. Serre, \href{https://doi.org/10.1007/978-1-4684-9458-7}{\emph{Linear Representations of Finite Groups}},
Graduate Texts in Mathematics 42, Springer, New York, 1977.
\bibitem[T]{Taylor}
R. Taylor,
\href{https://doi.org/10.1215/S0012-7094-91-06312-X}{Galois representations associated to Siegel modular forms of low weight},
Duke Math. J. \textbf{63} (1991), 281--332.
\bibitem[Tr]{Tr}
G. M. Tracey,
\href{https://doi.org/10.1016/j.jalgebra.2016.04.021}{Generating minimally transitive permutation groups},
J. Algebra \textbf{460} (2016), 380--386.
\bibitem[W]{Wong}
P.-J. Wong,
\href{https://doi.org/10.1142/S1793042117500865}{A variant of Heilbronn characters},
Int. J. Number Theory \textbf{13} (2017), 1547--1570.
\end{thebibliography}
\end{document}